\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}

\newcommand{\FF}{\mathbb{F}}

\title{Nontrivial bounds for Carbery's rectangle problem}
\author{Vjekoslav Kova\v{c}}
\date{November 30, 2026}

\begin{document}

\begin{abstract}
Carbery, Christ, and Wright asked whether every set of positive measure in the unit square contains the four vertices of an axis-parallel rectangle whose area is at least a fixed positive multiple of the square of the measure of the set. We give a quantitative disproof of this conjecture.
\end{abstract}

\maketitle

\section{Introduction}

For a measurable set $E\subseteq[0,1]^2$, write $|E|$ for its Lebesgue measure and $M(E)$ for the supremum of the areas of axis-parallel rectangles with all four vertices in $E$. Set $M(E)=0$ if there is no such rectangle. For $0<\alpha\le1$, write
\[
 F(\alpha)=\inf\{M(E):E\subseteq[0,1]^2\text{ is measurable and }|E|=\alpha\}.
\]
Carbery, Christ, and Wright~\cite[Problem~6.1]{CCW} asked whether $F(\alpha)\ge c\alpha^2$ for some absolute constant $c>0$ and all $0<\alpha\le1$. A diagonal strip gives the upper bound $F(\alpha)\le\alpha^2$. Carbery and Wright~\cite[p.~20]{CW} restated the question, and Green~\cite[Problem~85]{Green} posed it for open sets (which is not any less general, due to the regularity of the Lebesgue measure).

The question arose in the study of sublevel sets. Carbery, Christ, and Wright~\cite[Proposition~6.1]{CCW} proved a lower bound of order $\alpha^2/\log(1/\alpha)$ for small $\alpha$. Keleti~\cite[Proposition~3.1]{Keleti} gave the explicit estimate $\alpha^2\le 2A\log(1/A)+A^2$, where $A=M(E)$ and $\alpha=|E|$. Throughout, $\log$ denotes the natural logarithm.

\begin{theorem}\label{main}
There is an absolute constant $C>0$ such that, for all sufficiently small $\alpha>0$,
\[
 \frac{\alpha^2}{2\log(1/\alpha)+\log\log(1/\alpha)+C}
 \ \le\ F(\alpha)\ \le\ \frac{C\alpha^2}{\log\log\log(1/\alpha)}.
\]
\end{theorem}

The upper bound gives $F(\alpha)/\alpha^2\to0$ as $\alpha\downarrow0$, disproving the conjecture of Carbery, Christ, and Wright. The examples in Section~\ref{sec:upper} are open, so they also give a negative answer to Green's formulation.

Gibson~\cite[Section~1.2 and Appendix~B]{Gibson} used unions of diagonal strips to bound the proposed constant $c$ from above. Guth~\cite{Guth} studied a special case in which part of $E$ is prescribed, and Juvekar~\cite{Juvekar} recovered the logarithmic estimate for a family of sets parametrized by graphs. Katz~\cite{Katz} proved that if one also allows possibly self-crossing axis-parallel hexagons, then some rectangle or hexagon with vertices in $E$ has unsigned area at least $c|E|^2$. Keleti~\cite[Section~3]{Keleti} studied how large the intersection $E\cap R$ can be when the four vertices of the rectangle $R$ belong to $E$. The papers \cite{Kovac,KP,BK} contain numerous related results and problems on configurations of prescribed area.

We present a self-contained proof of Theorem~\ref{main}. It was also formally verified in Lean 4 \cite{Palomar}.

%%%%%

\section{Proof of the lower bound}

Fix a measurable $E\subseteq[0,1]^2$ of measure $\alpha>0$ and put $A=M(E)$. For $t>0$, let $B_t=E\cap(E-(0,t))$ and $\beta(t)=|B_t|$. If $E_x$ denotes the vertical section of $E$ at $x$, then Fubini's theorem and Cauchy--Schwarz give
\begin{equation}\label{overlap}
 2\int_0^1\beta(t)\,dt=\int_0^1 |E_x|^2\,dx\ge\alpha^2.
\end{equation}
Every horizontal section of $B_t$ has diameter at most $A/t$, since any two of its points at distance $h$ give a rectangle of area $ht$ with vertices in $E$. Thus $\beta(t)\le A/t$. In particular, \eqref{overlap} implies $A>0$.

For small $t$ we need a better bound. Fix $t$ and write $\beta=\beta(t)$. For $h>0$, the set $B_t\cap(B_t-(h,0))$ is empty when $h>A/t$, by the preceding diameter bound. Its vertical sections have diameter at most $A/h$, since two points in such a section give a rectangle of width $h$ with vertices in $B_t\subseteq E$. Applying \eqref{overlap} to the horizontal sections of $B_t$ now gives
\[
 \beta^2\le 2\int_0^{A/t}\min(\beta,A/h)\,dh
 \le 2A\bigl(1+\log_+(\beta/t)\bigr),
\]
where $\log_+ v=\max(0,\log v)$ for $v>0$ and $\log_+0=0$. Put $t=u\sqrt A$ and $b=\beta(t)/\sqrt A$. For $0<u\le1$, $\log_+(b/u)\le\log_+ b+\log(1/u)$ and $\log_+ b\le b^2/4$. Hence $b\le2\sqrt{1+\log(1/u)}$. The latter function is integrable on $(0,1)$, so
\[
 \int_0^{\sqrt A}\beta(t)\,dt=O(A).
\]
On $[\sqrt A,1]$ we use $\beta(t)\le A/t$. Substitution in \eqref{overlap} yields $\alpha^2\le A\bigl(\log(1/A)+O(1)\bigr)$.

Finally, set $w=\alpha^2/A$ and $L=\log(1/\alpha)$. Then $w\le 2L+\log w+O(1)$. Since $\log w\le w/2$, we first get $w\le 4L+O(1)$ and then, by substitution, $w\le 2L+\log L+O(1)$ for $L\ge1$. Taking the infimum over $E$ proves the lower bound in Theorem~\ref{main}.

%%%%%

\section{Proof of the upper bound}\label{sec:upper}

The grid construction uses the point--line incidence $b+d=ac$ over a finite field of odd characteristic. Two distinct lines share at most one point, so the incidence matrix contains no $2$ by $2$ submatrix of ones, as in Reiman's construction for the Zarankiewicz problem~\cite{Reiman}. The equivalent form $(a^2+2b)+(c^2+2d)=(a+c)^2$ relates it to the classical Sidon parabola of Erd\H{o}s and Tur\'an~\cite{ET}. See also Eberhard and Manners~\cite[Construction~1]{EM} for the finite-field formulation. We impose the incidence condition on a set of coordinates determined by $a+c$.

Take a tower of successive quadratic extensions of $\FF_3$, starting with the basis $(1)$. At each step $K(u)=K\oplus uK$, append to the ordered basis of $K$ its multiples by $u$. Call the coordinates in these bases digits, and put $n_K=[K:\FF_3]$. In any tower field $F\supseteq K$, write $\pi_K:F\to K$ for projection onto the first $n_K$ digits and $V_K=\ker\pi_K$. Each summand appended after $K$ is a $K$-vector space, so $V_K$ is a $K$-vector space and $F=K\oplus V_K$.

\paragraph{Choosing the subsets.}
Fix an integer $s\ge1$ and put $P=3^s$. Start at the first tower field of degree at least $2s$. In each round $r=1,\ldots,P$, if the current field has degree $n$, reserve digit position $t_r=n+1$. Assign the next $2\cdot3^{r-1}$ successive fields, one each, to the words $w\in\FF_3^r$ whose last digit is nonzero. Take the last of these fields as the current field for the next round.

For each assigned field $K$, its top block consists of its last $s$ digits, in increasing order of position. Since the degree doubles at each extension and $n\ge2s$, the top blocks of all assigned fields are pairwise disjoint and avoid all reserved positions. For the field $K$ assigned to $w=(w_1,\ldots,w_r)$, let $X_K$ consist of the elements of $K$ such that
\begin{itemize}
\item the digit at $t_i$ equals $w_i$ for $1\le i\le r$, and the top block of $K$ equals $v=(1,0,\ldots,0)\in\FF_3^s$,
\item for each earlier round $i<r$ in which the prefix $(w_1,\ldots,w_i)$ was assigned a field $J$, the top block of $J$ differs from $v$.
\end{itemize}
There is at most one such exclusion per earlier round. Since the digit positions involved are disjoint,
\[
 d_K:=\frac{|X_K|}{|K|}\ge\frac{3^{-r}}{P}(1-P^{-1})^{r-1}.
\]
Let $F$ be the last assigned field and $q=|F|$. The sets $\pi_K^{-1}(X_K)$ in $F$ are pairwise disjoint. Indeed, two words either disagree on a common reserved position or one is a prefix of the other. In the latter case the longer word excludes the top block required by the shorter word. Each set $\pi_K^{-1}(X_K)$ has size $qd_K$. Summing first within each round gives
\begin{equation}\label{mass}
 1\ge D:=\sum_K d_K\ge\frac{2}{3P}\sum_{r=1}^P(1-P^{-1})^{r-1}
 =\frac23\bigl(1-(1-P^{-1})^P\bigr)\ge\frac23(1-e^{-1}).
\end{equation}

\paragraph{The marked grid.}
On each axis label the $q^2$ successive open intervals of length $q^{-2}$ by the pairs $(a,b)\in F^2$, in lexicographic order on the digits
\[
 (a_{n_F},\ldots,a_1,b_1,\ldots,b_{n_F}),\quad 0<1<2.
\]
Mark the cell in row $(a,b)$ and column $(c,d)$ if, for some assigned field $K$,
\begin{equation}\label{incidence}
 a+c\in X_K,\quad b+d-ac\in V_K.
\end{equation}
In each row, each $x\in X_K$ determines $c=x-a$ and leaves $q/|K|$ choices for $d$. The $X_K$ are pairwise disjoint, so each row has exactly $qD$ marks. The union $E_s$ of the marked open cells has measure $\alpha_s=D/q$.

\paragraph{Bounding the rectangle area.}
Any axis-parallel rectangle with vertices in $E_s$ determines four marked cells in rows $(a_i,b_i)$ and columns $(c_j,d_j)$, $i,j\in\{0,1\}$. The two row labels or the two column labels may coincide. Write $x_{ij}=a_i+c_j$, and let $K$ be the largest of the four fields selected by \eqref{incidence}. Permute the rows and columns so that $x_{00}\in X_K$. In position $n_K-s+1$, elements of $X_K$ have digit $1$ and elements of any smaller assigned field have digit $0$. The identity $x_{00}+x_{11}=x_{01}+x_{10}$ in characteristic three therefore forces at least one of $x_{01},x_{10}$ to lie in $X_K$. By symmetry of \eqref{incidence} we may assume $x_{01}\in X_K$.

Let $r$ be the round of $K$, and suppose $h=c_1-c_0\ne0$. Since $h=x_{01}-x_{00}$, its digits at $t_1,\ldots,t_r$ vanish. Thus $x_{10}$ and $x_{11}=x_{10}+h$ agree at these positions. For a field assigned by round $r$, every selected element has its assigned word in these positions, padded with zeros after its own round. These padded words are distinct because the last digit of each word is nonzero. Hence $x_{10},x_{11}\in X_J$ for the same field $J\subseteq K$.

All four residuals $b_i+d_j-a_ic_j$ lie in $V_J$ because $V_K\subseteq V_J$. Their alternating sum gives $(a_1-a_0)h\in V_J$. Since $h=x_{11}-x_{10}\in J\setminus\{0\}$ and $V_J$ is a $J$-vector space, we have $a_1-a_0\in V_J$. Therefore $\pi_J(x_{00})=x_{10}\in X_J$. As $x_{00}\in X_K$, disjointness of the sets $\pi_H^{-1}(X_H)$ forces $J=K$. It follows that $a_1-a_0=x_{10}-x_{00}\in K\cap V_K=\{0\}$. We have proved that $a_0=a_1$ or $c_0=c_1$.

By symmetry take $c_0=c_1$, and choose the row numbering so that $x_{00}\in X_K$. Subtracting its two residuals gives $d_1-d_0\in V_K$. The column labels thus agree on all $c$-digits and on the first $n_K$ digits of $d$, so both column intervals lie in a block of length $1/(q|K|)$. The digits of every $x_{ij}$ above position $n_K-s+1$ vanish, by the choice of the top block of $K$ and the spacing of the smaller fields. Since $a_1-a_0=x_{10}-x_{00}$, the row labels agree on all $a$-digits above that position. Their intervals lie in a block of length $3^{n_K-s+1}/q=3|K|/(Pq)$. Multiplying the two lengths and using \eqref{mass} gives
\begin{equation}\label{area}
 M(E_s)\le\frac{3}{Pq^2}\le\frac{C\alpha_s^2}{P}.
\end{equation}

\paragraph{Passing to arbitrary densities.}
There are $\sum_{r=1}^P2\cdot3^{r-1}=3^P-1$ assigned fields. Thus $q=3^{2^{k_s}}$, where $k_s=\lceil\log(2s)/\log 2\rceil+3^P-1$. By \eqref{mass}, $1/\alpha_s=q/D$ lies between $q$ and an absolute multiple of $q$. Consequently $\alpha_s\to0$ and $\log\log\log(1/\alpha_s)\le CP=C3^s$.

For sufficiently small $\alpha>0$, choose the largest $s$ with $\alpha\le\alpha_s$. Then $\alpha>\alpha_{s+1}$, so $\log\log\log(1/\alpha)\le C3^{s+1}=3CP$. Put $m=\lfloor\alpha_s/\alpha\rfloor$ and $b=\sqrt{\alpha/(m\alpha_s)}\le1/m$. Place $m$ copies of $E_s$, each scaled by $b$ in both directions, in distinct diagonal squares of an $m$ by $m$ partition of the unit square. The copies have disjoint projections on both axes, so any rectangle with vertices in their union $E$ has all four vertices in a single copy. Thus $|E|=mb^2\alpha_s=\alpha$ and, by \eqref{area},
\[
 M(E)\le b^2 M(E_s)\le \frac{C\alpha^2}{P}\frac{\alpha_s}{m\alpha}
 \le \frac{2C\alpha^2}{P}.
\]
Together with the bound on $\log\log\log(1/\alpha)$, this proves the upper bound in Theorem~\ref{main}.

%%%%%

\section*{AI disclosure}
An initial variant of the proof was found autonomously by OpenAI's ChatGPT-6 Astra on November 10, 2026. Some sharpening and additional copyediting were performed by OpenAI's ChatGPT-6.2 Astra on November 29, 2026. The uploader claims no credit for the mathematical ideas. Formal verification in Lean 4 was done by OpenAI's ChatGPT-6.2 Astra, and the formalized proof has been deposited in the Palomar registry \cite{Palomar}.

%%%%%

\end{document}